\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Local stationary-state obstructions for fermionic Gibbs states},pdfauthor={Mark Gladden},pdfsubject={CXS61-12i, consolidated manuscript, final refinement passB}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}

\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\av}[1]{\left\langle#1\right\rangle}
\newcommand{\avN}[1]{\left\langle#1\right\rangle_N}

\newcommand{\SNR}{\mathcal S_{N,R}}
\title{Local stationary-state obstructions\\for fermionic Gibbs states}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{8 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We study whether a prescribed fermionic Gibbs state can be stationary under autonomous Lindblad dynamics whose individual jumps have strictly bounded CAR support. The jumps may be nonlinear, complex, parity mixed and inhomogeneous; the coherent Hamiltonian is unrestricted. For the centered periodic nearest-neighbor $t$--$V$ model, every fixed range $R$ and compact positive finite inverse-temperature interval admit an explicit weak-interaction window, independent of even ring size $N\ge4R$, in which stationarity is impossible unless every jump is scalar. The proof combines a strict free thermal witness, the standard XXZ conserved-charge hierarchy with an explicit periodic-CAR conversion, and the local Gibbs estimate $\|\rho_U|_Y-\rho_0|_Y\|_1\le4|Y|\sqrt{10}\beta|U|$. Grouped Matsubara atoms give a constant-over-$\beta$ window at sufficiently low temperature for each fixed $R$. Explicit three-mode certificates are $|U|\le10^{-9}$ at $\beta=7/10$, and $|U|\le3/(10^{10}\beta)$ for $\beta\ge40$, on every even ring $N\ge12$. Separately, central free witnesses on selected arithmetic ring families exclude a finite-volume trace-norm neighborhood of the target. These conservative estimates are not optimal thresholds, a size-uniform approximation floor, or an obstruction to quasi-local Gibbs samplers. Ten Lean modules verify selected algebraic and error-budget steps; the operator and all-order hierarchy arguments remain analytic.
\end{abstract}
\vspace{0.5em}
\begin{center}\footnotesize Research manuscript. Scientific scope, computational evidence and formalization limits are separated in Section~\ref{sec:verification}.\end{center}
\vspace{0.5em}]
\section{Introduction}
A local reservoir can act on every operator in its support, not just on one-particle amplitudes. Moreover, coherent dynamics may compensate dissipative motion of a state. A failure of a Gaussian, translation-invariant or detailed-balanced construction therefore does not by itself exclude stationary preparation by general local noise. We ask whether a fixed thermal target can be stationary when every jump belongs to the CAR algebra of a short interval, while the coherent Hamiltonian is arbitrary.

The distinction between strict and approximate locality is central. Weakly interacting fermionic Gibbs samplers with quasi-local filtered jumps are known~\cite{smid,tong}. Their tails are allowed to reach beyond every fixed interval. Our obstruction concerns exactly supported jumps and does not contradict those constructions. It also concerns only a specific equilibrium target. The existence of correlated stationary states for other local generators is not at issue.

Our argument uses established frameworks. Spectral stabilizability identifies which dissipative motions can be compensated coherently~\cite{linowski}. CP-local passivity characterizes the sign of local-channel changes of an observable~\cite{frey,alhambra}. Local cooling limitations with arbitrary coherent control have also been studied~\cite{znidaric}. The XXZ commuting hierarchy, its bulk boost construction and its free triangular structure are standard~\cite{grabowski}. We do not claim those principles as new. The contribution developed here is their support-controlled application to all nonlinear interval-CAR jumps, together with explicit size-uniform local-continuity and determinant bounds for this model.

There are two different conclusions. The main interacting result excludes the exact Gibbs target for every allowed even size in a uniform weak-coupling window. A separate free result excludes a ball of arbitrary nearby states, but its radius depends on global finite-volume spectral gaps and its ring families satisfy extra arithmetic conditions. Combining their wording would incorrectly suggest a uniform approximation obstruction; we keep their hypotheses and constants separate.

\section{Model and main statements}\label{sec:model}
Let $c_x$, $x\in\mathbb Z/N\mathbb Z$, obey the CAR on the full $2^N$-dimensional Fock space, with $c_N=c_0$ and $n_x=c_x^\dagger c_x$. Define
\begin{equation}\label{eq:H0}
H_0=-\sum_x(c_x^\dagger c_{x+1}+\mathrm{h.c.}),
\qquad \rho_0=\frac{e^{-\beta H_0}}{\Tr e^{-\beta H_0}},
\end{equation}
\begin{equation}\label{eq:HU}
\begin{split}
H_N(U)&=H_0+UV_N,\\
V_N&=\sum_x(n_x-\tfrac12)(n_{x+1}-\tfrac12),\\
\rho_U&=e^{-\beta H_N(U)}/\Tr e^{-\beta H_N(U)}.
\end{split}
\end{equation}
Hopping is the energy unit and $0<\beta<\infty$. The ensemble is not projected onto a particle-number or parity sector. The centered interaction is part of the model; arbitrary chemical potential is not included in the interacting theorem.

For a mode set $X$, let $\A_X$ be the algebra generated by $c_x,c_x^\dagger$, $x\in X$. The allowed generators admit a finite decomposition
\begin{equation}\label{eq:L}
\begin{split}
\mathcal L(\sigma)&=-i[K,\sigma]+\sum_a\D[J_a](\sigma),\\
\D[J](\sigma)&=J\sigma J^\dagger-\tfrac12\{J^\dagger J,\sigma\},
\end{split}
\end{equation}
where $K=K^\dagger$ is unrestricted, and each $J_a\in\A_{X_a}$ is supported on a cyclic interval of at most $R$ consecutive modes. At least one jump is nonscalar. Rates are absorbed into the jumps. A positive local Kossakowski block is covered when it admits such a supported-jump decomposition; unrestricted coefficients mixing different patches need not do so. No detailed balance, bath translation symmetry, Gaussian evolution, unique stationary state or bound on $K$ is assumed.

CAR support of odd operators is not periodic-spin tensor support. In particular, the two ends of an interval may cross the ring seam. A collective sum of short operators within one jump can have large support and is not automatically admitted (Fig.~\ref{fig:support}). For a traceless jump on an $r$-mode patch define
\begin{equation}\label{eq:s}
s(J)=2^{-r}\Tr_X(J^\dagger J),\qquad \|J\|^2\le2^r s(J).
\end{equation}
Padding by identity factors leaves $s$ unchanged. For a general jump, subtract its scalar part and split the remaining even and odd parity parts. The strength in every coercive bound below means the sum of their squared sizes. It vanishes exactly for scalar jumps.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{support.pdf}
\caption{Each jump must lie in one cyclic interval. The restriction is on CAR support of the whole jump, not its polynomial degree or parity. Different jumps can use different intervals, while $K$ is unrestricted. This schematic is not a numerical theorem test.}\label{fig:support}
\end{figure}

\begin{theorem}[Uniform weak-interaction exclusion]\label{thm:interacting}
Fix an integer $R\ge1$ and $0<b\le B<\infty$. The explicit number $u_{R,[b,B]}>0$ in~\eqref{eq:bandwindow} is independent of $N$ and has this property: for every even $N\ge4R$, every $\beta\in[b,B]$, and every $|U|\le u_{R,[b,B]}$, the state $\rho_U$ is not stationary under any generator~\eqref{eq:L} with a nonscalar jump. Furthermore, explicit $c_R>0$ and $B_R<\infty$ in~\eqref{eq:literalcold} give the same conclusion for $|U|\le c_R/\beta$ whenever $\beta\ge B_R$.
\end{theorem}
The order of quantifiers matters: $R$ and the temperature band are fixed before the coupling is chosen. No nonzero interaction is claimed to work at every range or every temperature.

\begin{corollary}[Small-range certificates]\label{cor:smallranges}
For two-adjacent-mode jumps, $|U|\le10^{-6}$ is sufficient at $\beta=7/10$ for every even $N\ge8$. For jumps on at most three consecutive modes, the sufficient windows are
\begin{equation}\label{eq:rounded}
\begin{cases}
|U|\le10^{-9},&\beta=7/10,\ N\ge12,\\
|U|\le3/(10^{10}\beta),&\beta\ge40,\ N\ge12,
\end{cases}
\end{equation}
with $N$ even in both cases. All other hypotheses of Theorem~\ref{thm:interacting} remain in force.
\end{corollary}
These are deliberately conservative certificates, not critical couplings or estimates of optimal local preparation. The supplement's \texttt{evidence/CERTIFICATE\_INDEX.md} maps these rounded windows and the eight-site radii to their exact programs, outputs and regeneration command. Sections~\ref{sec:thermal}--\ref{sec:smallranges} prove the interacting statements. Section~\ref{sec:finite} develops the distinct finite-volume neighborhood theorem. For that purpose, $\SNR$ denotes all density matrices stationary for some generator~\eqref{eq:L} with positive total scalar-free strength $S=\sum_a s(J_a)$.

\section{Strict drift from thermal populations}\label{sec:thermal}
Write $k=2\pi j/N$, $d_k=N^{-1/2}\sum_xe^{-ikx}c_x$, and $n_k=d_k^\dagger d_k$. At~\eqref{eq:H0}, the occupations are independent with
\begin{equation}\label{eq:f}
f_k=\av{n_k}_{\rho_0}=(1+e^{-2\beta\cos k})^{-1}.
\end{equation}
The dynamics itself need not preserve a Gaussian family.

\subsection{Exact graded derivative identity}
For a homogeneous jump of parity $p\in\{0,1\}$ define
\begin{equation}\label{eq:derivs}
b_k=d_kJ-(-1)^pJd_k,\quad
 a_k=d_k^\dagger J-(-1)^pJd_k^\dagger.
\end{equation}
\begin{lemma}[Population identity]\label{lem:population}
For a faithful gauge-invariant Gaussian state diagonal in natural modes with occupation $f_k$, one has
\begin{equation}\label{eq:population}
\Tr(n_k\D[J](\rho))
=(1-f_k)\av{b_k^\dagger b_k}_\rho
-f_k\av{a_k^\dagger a_k}_\rho.
\end{equation}
\end{lemma}
\begin{proof}
Place mode $k$ first in Fock ordering. Write
\[
d_k=\begin{pmatrix}0&I\\0&0\end{pmatrix},\quad
\rho=\begin{pmatrix}(1-f_k)\tau&0\\0&f_k\tau\end{pmatrix},\quad
J=\begin{pmatrix}U&V\\W&Z\end{pmatrix}.
\]
The population derivative is $(1-f_k)\Tr(\tau W^\dagger W)-f_k\Tr(\tau V^\dagger V)$. With $s=(-1)^p$, the first derivative norm equals
\[
\Tr(\tau W^\dagger W)+f_k\Tr\bigl(\tau(Z-sU)^\dagger(Z-sU)\bigr),
\]
and the second equals
\[
\Tr(\tau V^\dagger V)+(1-f_k)\Tr\bigl(\tau(U-sZ)^\dagger(U-sZ)\bigr).
\]
The extra forms agree because $U-sZ=-s(Z-sU)$, and cancel in~\eqref{eq:population}. No stationarity assumption is used.
\end{proof}

Real-space graded derivatives $b_x,a_x$ vanish for $x\notin X$ when $J\in\A_X$. This is the reason for grading. Ordinary commutators of disjoint odd operators would not have the required support property. Since $[n_k,\rho_0]=0$, the coherent drift against every $n_k$ vanishes for every $K$.

\subsection{A strict witness for every local jump}
Write $\avN v=N^{-1}\sum_kv(k)$ for the ring average. Seek a real reflection-even function $W(k)$ satisfying
\begin{equation}\label{eq:moments}
\begin{aligned}
\avN{W\cos(\ell k)}&=0,\\
\avN{Wf\cos(\ell k)}&=-\delta_{\ell0},\quad 0\leq\ell<R.
\end{aligned}
\end{equation}
Put $O=\sum_kW(k)n_k$. Fourier expansion of~\eqref{eq:population} gives the exact identity
\begin{equation}\label{eq:gram}
\Tr(O\D[J](\rho_0))
=\sum_{x\in X}\av{b_x^\dagger b_x+a_x^\dagger a_x}_{\rho_0}.
\end{equation}
Indeed, every difference of two unwrapped coordinates in the patch has magnitude at most $R-1$. The weighted Fourier coefficients of $W(1-f)$ and $-Wf$ are both $\delta_{xy}$ there, by~\eqref{eq:moments}; reflection symmetry annihilates their sine parts. For a seam-crossing interval the unwrapped coordinates give the same ring-momentum phases. The use of an average in~\eqref{eq:moments} cancels the $N^{-1}$ from the mode derivatives, so there is no additional factor $N^{-1}$ in~\eqref{eq:gram}.

Expand a traceless jump on an $R$-mode containing patch as $J=\sum_{T\ne\varnothing}j_TE_T$ in Hermitian Clifford monomials orthonormal for $2^{-R}\Tr_X$. For a homogeneous component of parity $p$, put $\delta_\ell J=\gamma_\ell J-(-1)^pJ\gamma_\ell$. On a basis monomial, $\delta_\ell E_T$ vanishes if $\ell\notin T$ and equals $2\gamma_\ell E_T$ if $\ell\in T$. For fixed $\ell$, the resulting monomials from distinct $T$ are orthogonal. Pairing the two Majoranas on a mode, the sum of creator and annihilator squared derivative norms is one half of their Majorana sum. Thus, at the local tracial state,
\begin{equation}\label{eq:clifford}
\sum_x\av{b_x^\dagger b_x+a_x^\dagger a_x}_{\rm tr}
=2\sum_{T\ne\varnothing}|T|\,|j_T|^2\geq2s(J).
\end{equation}
Let $f_{\min}=(1+e^{2\beta})^{-1}$. The restricted covariance has eigenvalues in $[f_{\min},1-f_{\min}]$, so its Gaussian density matrix obeys $\rho_X\geq f_{\min}^R I$. Applying this to the positive derivative squares yields
\begin{equation}\label{eq:alpha}
\Tr(O\D[J](\rho_0))\geq\alpha_Rs(J),\qquad
\alpha_R=2^{R+1}f_{\min}^R>0.
\end{equation}
For parity-mixed jumps, write $J=J_{\rm e}+J_{\rm o}$. The cross terms have zero expectation against the even state and even observable. The normalized squared sizes add, so the same bound covers every complex traceless jump, not only selected homogeneous examples.

\subsection{Exact-target exclusion without centrality}
The following broader parameter statement does not imply a neighborhood theorem.
\begin{proposition}[Exact free target]\label{prop:exact}
For $H=\mu\sum_xn_x-t\sum_x(c_x^\dagger c_{x+1}+\mathrm{h.c.})$, $t\ne0$, $\mu\in\R$, $0<\beta<\infty$, and $N\geq4R-2$, the exact Gibbs state is not in $\SNR$.
\end{proposition}
\begin{proof}
Sum~\eqref{eq:population} over the jumps. Their derivative Gram spectra $A(k),B(k)$ are nonnegative trigonometric polynomials of degree at most $R-1$, because the separate supports have that diameter after unwrapping. At stationarity,
\[
A(k)=e^{-\beta\mu+2\beta t\cos k}B(k).
\]
Reflection averaging gives polynomials $P(u),Q(u)$, of degree at most $R-1$, satisfying $P(u)=e^{au+b}Q(u)$ at $\lfloor N/2\rfloor+1\geq2R$ distinct cosine values; $a=2\beta t\ne0$.

A nonzero function $P-e^{au+b}Q$ of these degrees has at most $2R-1$ distinct real zeros. Differentiate $R$ times to remove $P$. The remainder is an exponential times $(D+a)^RQ$, a nonzero polynomial of degree at most $R-1$ if $Q\ne0$, since $a\ne0$. Rolle's theorem gives the stated count. Therefore $P=Q=0$. Nonnegativity gives $A(k)=B(k)=0$ at every momentum. Faithfulness then forces all graded derivatives to vanish. The graded center of a finite CAR algebra consists only of even scalars, so every jump was scalar.
\end{proof}

The same zero count proves independence of the $2R$ constraints~\eqref{eq:moments}. A witness therefore exists at the exact target even outside the arithmetic families in the finite-volume theorem (Theorem~\ref{thm:main}). It need only commute with the state. Centrality, required only for the finite-volume neighborhood theorem in Section~\ref{sec:finite}, is a stronger property and cannot be inferred from this exact-target argument.

\section{All-temperature finite-ring interpolation}\label{sec:interpolation}
Set $s=\lceil R/2\rceil$, $p=\lfloor R/2\rfloor$, and define
\begin{equation}\label{eq:mj}
m_j=2(p+j)+1,\qquad 0\le j<s.
\end{equation}
Thus $R\le m_j\le 2R-1$. For even $N\geq4R$, let
\begin{equation}\label{eq:evenM}
\begin{aligned}
W(k)&=\sum_{j=0}^{s-1}a_j\cos(m_jk),\\
M_{\ell j}&=\avN{f(k)\cos(2\ell k)\cos(m_jk)}.
\end{aligned}
\end{equation}
The first constraints~\eqref{eq:moments} follow from Fourier orthogonality. The remaining odd-$\ell$ constraints follow from $k\mapsto k+\pi$, $f\mapsto1-f$, and $W\mapsto-W$. The even constraints are exactly $Ma=-e_0$, with $0\leq\ell,j<s$.

\begin{lemma}[Finite-ring interpolation]\label{lem:even}
For even $N\geq4R$ and every finite $\beta>0$, the matrix $M$ in~\eqref{eq:evenM} is nonsingular. Thus~\eqref{eq:moments} has a solution in the specified odd harmonics.
\end{lemma}
\begin{proof}
For $a=0,1,\ldots$, define
\begin{equation}\label{eq:atoms}
A_a=\frac{(2a+1)\pi}{2\beta},\quad
 t_a=\sqrt{1+A_a^2}-A_a,\quad
 w_a=\frac1{\beta\sqrt{1+A_a^2}}.
\end{equation}
Logarithmically differentiating the classical product
\[
\cosh z=\prod_{a\ge0}\left(1+\frac{4z^2}{(2a+1)^2\pi^2}\right)
\]
gives $\tanh z/z=\sum_{a\ge0}8/((2a+1)^2\pi^2+4z^2)$, with the value at zero understood by continuity. The product and differentiated series converge locally uniformly away from the zeros. Substituting $z=\beta\cos k$ gives the infinite-ring coefficient, for positive odd $m$,
\[
g_{m,\infty}=\av{f(k)\cos(mk)}_\infty
=(-1)^{(m-1)/2}\sum_aw_at_a^m.
\]
Summing the finite-ring Fourier aliases gives, with $\tau=(-1)^{N/2}$,
\begin{equation}\label{eq:alias}
g_{m,N}=(-1)^{(m-1)/2}\sum_aw_a
\frac{t_a^m-\tau t_a^{N-m}}{1-\tau t_a^N},
\end{equation}
for $0<m<N$, $m$ odd. The sign $\tau$ is essential, including for $N$ divisible by four.

Remove the row sign $(-1)^\ell$ and column sign $(-1)^{p+j}$ from $M$. Put
\[
y_a=t_a^2,\quad L=N/2-2p-1\geq2s-1,\quad
 \xi(y)=\tfrac12(y+y^{-1}).
\]
The resulting matrix is the positive cross-moment matrix
\begin{equation}\label{eq:cross}
\begin{aligned}
\widetilde M_{\ell j}&=\sum_a\omega_a T_\ell(\xi(y_a))C_j(y_a),\\
\omega_a&=\frac{w_at_a^{2p+1}}{1-\tau t_a^N}>0,\\
C_j(y)&=y^j-\tau y^{L-j}.
\end{aligned}
\end{equation}
Here $T_\ell$ is the Chebyshev polynomial. The identity also covers $\ell=0$ with $T_0=1$.

The row functions form a Chebyshev system on $(0,1)$: $\xi$ is strictly decreasing and $T_0,\ldots,T_{s-1}$ span degrees $0$ through $s-1$. The column functions do also. Indeed, for a nonzero real combination
\[
P(y)=\sum_{j=0}^{s-1}v_j(y^j-\tau y^{L-j}),
\]
the low and high exponent blocks are disjoint and $y^LP(1/y)=-\tau P(y)$. Positive roots other than $1$ occur in reciprocal pairs. If $\tau=1$, there is a root at $1$, while Descartes' rule allows at most $2s-1$ positive roots counted with multiplicity. If $\tau=-1$, the mirrored coefficient sequence has at most $2s-2$ sign changes. Either way, $P$ has at most $s-1$ roots in $(0,1)$. Zero coefficients only reduce these bounds.

Thus both evaluation determinants have a fixed nonzero sign on ordered $s$-tuples of distinct points. For a cutoff $A$, let $\mathcal I_A$ contain the increasing tuples $a_0<\cdots<a_{s-1}$ in $\{0,\ldots,A\}$. Finite Cauchy--Binet for the truncated matrix reads
\begin{equation}\label{eq:CBexpanded}
\det\widetilde M^{[A]}=\sum_{\boldsymbol a\in\mathcal I_A}
\left(\prod_{i=0}^{s-1}\omega_{a_i}\right)D_T(\boldsymbol a)D_C(\boldsymbol a),
\end{equation}
where $D_T=\det[T_\ell(\xi(y_{a_i}))]_{\ell,i}$ and $D_C=\det[C_j(y_{a_i})]_{i,j}$. Increasing atom indices fix a decreasing node order, so the product of the two evaluation determinants has one common nonzero sign. Every weight is positive. As the truncation grows, the determinant cannot cancel. The entries converge: the smallest net power of $t_a$ is at least one, and $w_a=O(a^{-1})$, $t_a=O(a^{-1})$, so the slowest term is $O(a^{-2})$. The limiting determinant is therefore nonzero, since it already contains a strictly nonzero finite-atom contribution of its fixed sign. This proves the lemma.
\end{proof}

The nonsingularity assertion requires no coprimality. Coprimality is used only for the separate spectral-cluster result in Section~\ref{sec:finite}. For the interacting theorem, the interpolating coefficients are continued through exact conserved charges, rather than by following many-body eigenspaces.

\section{A quantitative local Gibbs estimate}\label{sec:continuity}
The interacting state is generally not Gaussian. We compare its full local density, not just its covariance, with the free state.
\begin{theorem}[Finite-patch continuity]\label{thm:continuity}
For $N\ge8$, any subset $Y$ of $L$ CAR modes, every $\beta>0$ and every real $U$,
\begin{equation}\label{eq:localtrace}
\|\rho_U|_Y-\rho_0|_Y\|_1
\le\min\{2,4L\sqrt{10}\beta|U|\}.
\end{equation}
Restrictions are states on the finite algebra $\A_Y$. No clustering assumption or thermodynamic limit is used.
\end{theorem}
\begin{proof}
Write $H_0=d\Gamma(h)$ and $a(f)=\sum_x\overline{f_x}c_x$. Direct CAR algebra gives
\[
[V_N,c_x]=-c_x(z_{x-1}+z_{x+1})=-A_x,
\qquad z_x=n_x-\tfrac12.
\]
Each $A_x$ is odd, has norm at most one and occupies three consecutive modes. If cyclic distance exceeds two, $\{A_x^\dagger,A_y\}=0$. Otherwise its norm is at most two. For $T=\sum_x\overline{f_x}A_x$, positivity of $TT^\dagger$ and the five-neighbor row-sum bound give
\begin{equation}\label{eq:oddcomm}
\|[V_N,a(f)]\|^2\le2\!\sum_{\operatorname{dist}(x,y)\le2}|f_x||f_y|
\le10\|f\|_2^2.
\end{equation}
Let $C=(1+e^{\beta h})^{-1}$. For any matrix $B$ set
\[
G(\tau)=\Tr\!\left(\rho_U^{1-\tau/\beta}a(e^{\tau h}f)
\rho_U^{\tau/\beta}B\right),\quad0\le\tau\le\beta.
\]
Differentiation cancels the free commutator because $[H_0,a(f)]=-a(hf)$. Thus $G'$ is $U$ times the same expression with $a(e^{\tau h}f)$ replaced by $[V_N,a(e^{\tau h}f)]$. Schatten H\"older yields
\[
|\Tr(\rho_U^{1-t}A\rho_U^tB)|\le\|A\|\|B\|,
\qquad0\le t\le1.
\]
The free multiplier obeys $\|e^{\tau h}C\|\le1$, since $r^t/(1+r)\le1$ for $r>0$. Integrating with $f=Cg$, and using $e^{\beta h}C=1-C$, gives
\begin{equation}\label{eq:balanceapprox}
\begin{split}
\big|\omega_U(a(Cg)B)-\omega_U(Ba((1-C)g))\big|\\
\le\epsilon\|g\|_2\|B\|,\qquad\epsilon=\sqrt{10}\beta|U|.
\end{split}
\end{equation}
Equivalently, the left side is $|\omega_U(a(g)B)-\omega_U(\{a((1-C)g),B\})|$.

Diagonalize $C_Y=P_YCP_Y$ in orthonormal modes $g_i$, with eigenvalues $\lambda_i\in(0,1)$ and annihilators $a_i$. For odd $B\in\A_Y$, the component of $(1-C)g_i$ outside $Y$ anticommutes with $B$. Hence, for $\sigma=\rho_U|_Y$,
\[
E_i=\lambda_i\sigma a_i-(1-\lambda_i)a_i\sigma,
\qquad\|E_i\|_1\le\epsilon.
\]
Here $\sigma$ is even and $E_i$ is odd. The odd projection of $B$ is norm contractive; trace duality over odd contractions is therefore sufficient. No Wick factorization of $\sigma$ is asserted.

Place mode $i$ first by a fermionic permutation. In the resulting occupation representation,
\[
\sigma=\begin{pmatrix}A&X\\X^\dagger&D\end{pmatrix},\quad
E_i=\begin{pmatrix}-(1-\lambda_i)X^\dagger&W\\0&\lambda_iX^\dagger\end{pmatrix},
\]
where $W=\lambda_iA-(1-\lambda_i)D$.
Compression and pinching imply $\|W\|_1,\|X\|_1\le\|E_i\|_1$. Define a CPTP reset $P_i$ by replacing that first mode with $\operatorname{diag}(1-\lambda_i,\lambda_i)$ and undoing the fermionic permutation. Then
\begin{equation}\label{eq:reseterror}
\|\sigma-P_i\sigma\|_1\le2\|W\|_1+2\|X\|_1\le4\epsilon.
\end{equation}
These are not assumed to be ordinary commuting tensor resets in one fixed Jordan--Wigner ordering. Nevertheless, $P_1\cdots P_L(\sigma)=\sigma_0\Tr\sigma$, where $\sigma_0=\rho_0|_Y$. To see this on matrix units $|n\rangle\langle m|$, a fermionic permutation only permutes occupations and supplies a ket and bra sign. If $n_i\ne m_i$, reset $i$ kills the unit. Otherwise it preserves every remaining bra/ket difference. Thus every initially off-diagonal unit is eventually killed. On diagonal units the signs cancel and successive resets produce the product thermal probabilities.

Finally,
\[
I-P_1\cdots P_L=\sum_iP_1\cdots P_{i-1}(I-P_i).
\]
CPTP trace-norm contraction on Hermitian differences, followed by~\eqref{eq:reseterror}, proves the bound $4L\epsilon$. The trace distance between states is at most two.
\end{proof}
This estimate compares the interacting family with its free reference. It is not a Lipschitz theorem between arbitrary interacting Gibbs states. For the only smaller rings needed later, $R=1$ and $N=4,6$, the global bound $\|\rho_U-\rho_0\|_1\le2\beta|U|\|V_N\|\le N\beta|U|/2$ suffices for the stated conservative budgets. An extensive norm is used only for these two fixed sizes.

\section{Conserved charges and the CAR boundary}\label{sec:hierarchy}
To continue a free separating observable, commutation with the actual interacting Gibbs state is essential. We use the standard regular six-vertex/XXZ hierarchy~\cite{grabowski}, not a new integrability construction. We state both the normalization and the boundary conversion, since a literal periodic-spin identification would give the wrong full-Fock boundary condition.

\subsection{Regular bulk hierarchy}
In the ordered two-spin basis $00,01,10,11$, take the six-vertex matrix with diagonal entries
\[
\frac{\sin(v+\eta)}{\sin\eta},\quad\frac{\sin v}{\sin\eta},\quad
\frac{\sin v}{\sin\eta},\quad\frac{\sin(v+\eta)}{\sin\eta},
\]
and central off-diagonal entries one. It obeys $R(0)=P$ and
\[
PR'(0)=\frac{XX+YY}{2\sin\eta}+\frac{\cot\eta}{2}(I+ZZ).
\]
Multiplying by $-\sin\eta$, choosing $\cos\eta=-U/2$ and subtracting $UI/4$ gives
\begin{equation}\label{eq:spindensity}
h(U)=-\tfrac12(XX+YY)+\tfrac U4ZZ.
\end{equation}
This is regular near $U=0$. We isolate the imported all-order input.
\begin{lemma}[Standard bulk XXZ hierarchy]\label{lem:standardhierarchy}
For the regular six-vertex family normalized to~\eqref{eq:spindensity}, the logarithmic transfer-matrix derivatives have mutually commuting translation sums. With the corresponding constant normalizations and lower-charge freedom, their local representatives can be generated by the bulk boost and have range at most their order $n$, starting from $r_2=h$.
\end{lemma}
This is the standard hierarchy result in Ref.~\cite{grabowski}, Section 2, Eqs.~(2.9)--(2.10) and (2.16)--(2.20), with the local boost structure in Section 5.1. Its use here is in translation classes on the line. The separate conversion to a finite CAR ring is proved below. Conservation of one arbitrary charge alone does not imply conservation of its boost.

Here is an explicit polynomial representative. Let $r_2=h$ and use Hermitian Majorana monomials $E_S=i^{|S|(|S|-1)/2}\prod_{j\in S}\gamma_j$, with ordered labels $\gamma_{2x},\gamma_{2x+1}$. Canonically translate each monomial so its first occupied site is zero. For each term $vE_S$ in $i[h_x,r_n]$, let $a$ be its first occupied site. Add $(x-a)vE_{S-2a}$ to $r_{n+1}$, summing $x=-1,\ldots,n-1$.

The weight follows by writing the formal boost as $i[\sum_z z h_z,\sum_y r_{n,y}]$ and setting $z=y+x$. After recentering at $\zeta=y+a$, the coefficient is $(\zeta+x-a)v$. The $\zeta$ term cancels by the bulk conservation identity; only $x-a$ remains. This argument is in translation classes of local densities on the line, not in the finite-ring matrix $\sum_xxh_x$.

The density $r_n$ has range at most $n$, is even, Hermitian and number conserving, and is polynomial in $U$. Conservation from the regular hierarchy holds on an open interval near zero, hence as a polynomial identity at every real $U$. At the free point its quadratic symbol satisfies
\begin{equation}\label{eq:boostsymbol}
p_2(k)=-2\cos k,\qquad p_{n+1}(k)=2\cos k\,p'_n(k).
\end{equation}
Indeed the one-particle bulk boost is $B_0=(Xh+hX)/2-h/2$, where $X$ is position and $h(k)=-2\cos k$. The identity $[X,p(k)]=ip'(k)$ gives $i[B_0,p]=-hp'=2\cos k\,p'$. The $h/2$ term commutes with the translation-invariant symbol. This establishes the free recurrence in our sign convention, consistent with the XX ladder in Ref.~\cite{grabowski}, Section 6.2.

For even $n=m+1$, write $p_{m+1}=2\sum_{\ell\le m,\ \ell\text{ odd}}c_{m\ell}\cos(\ell k)$. The leading coefficient is
\[
c_{mm}=(-1)^{(m+1)/2}(m-1)!\ne0,
\]
because two boost steps multiply the leading coefficient by $-n(n-1)$. Define, recursively over odd $m$,
\begin{equation}\label{eq:qrec}
q_m(U)=\frac{r_{m+1}(U)-\sum_{\ell<m,\ \ell\text{ odd}}c_{m\ell}q_\ell(U)}{c_{mm}}.
\end{equation}
There is no $U$-dependent singular division. The free limit is exactly the $m$th hopping density; $q_m$ has range at most $m+1$. In particular, $q_1=-h$.

\subsection{Periodization of a local identity}
On any unwrapped interval, Jordan--Wigner maps the parity-even spin algebra to the even CAR algebra on the same modes. These maps agree on nested intervals and translations and preserve products and commutators. Initial strings cancel for even products.

The bulk identity $[H,Q_m]=0$ is a coefficientwise cancellation of finite canonical monomial translation classes. At fixed order it can also be extracted from a sufficiently large auxiliary spin ring: bounded-support monomial orbit sums are independent when the complementary empty gap exceeds the support. This auxiliary ring is not identified with the target CAR ring. Writing $[\,\cdot\,]_{\mathrm{tr}}$ for a local density modulo translations, the bulk statement is
\[
b_m=\sum_x[h_x,q_m],\qquad [b_m]_{\mathrm{tr}}=0,
\]
where only overlapping bonds contribute. Signed periodization $\Pi_N$ sums the translated even-CAR image of a local density on the ring; hence $\Pi_N(b_m)=0$.

Map the bulk identity to even CAR polynomials and then sum its translates on the target ring, with actual signed cyclic Majorana reordering. Every overlapping bond-density commutator occupies at most $m+2$ sites. For $m\le2R-1$ and $N\ge4R$, this is strictly smaller than $N$, so no labels inside a product are identified. Disjoint even terms commute. Consequently periodization of the local zero identity gives
\begin{equation}\label{eq:exactcharges}
\begin{split}
[H_N(U),Q_{m,N}(U)]&=0,\\
Q_{m,N}(0)&=\sum_x(c_x^\dagger c_{x+m}+\mathrm{h.c.}).
\end{split}
\end{equation}
For $R=1$, conservation is also immediate from $Q_1=-H$. This is a full-Fock CAR statement, not a result in one parity sector. Exact finite-order computations check the construction but do not replace the all-order transfer-matrix input.

\subsection{Explicit density norm control}
Use the sum of absolute coefficients of all powers of $U$ in the Hermitian-Majorana basis. For $|U|\le1$ it bounds operator norm. At most $n+1$ bonds overlap a range-$n$ density, each recentering weight has magnitude at most $n$, and a commutator costs at most twice the product norms. Thus
\begin{equation}\label{eq:rawnorms}
B_2=\tfrac54,\qquad B_{n+1}=\tfrac52n(n+1)B_n
\end{equation}
bounds $r_n$. Define positive recursive bounds
\begin{equation}\label{eq:Snorms}
S_m=\frac{B_{m+1}+\sum_{\ell<m,\ \ell\text{ odd}}|c_{m\ell}|S_\ell}{|c_{mm}|},
\qquad S_R^*=\max_jS_{m_j}.
\end{equation}
They bound both the full coefficient norm and, after multiplication by $|U|$, the change from zero. These bounds are intentionally loose. Independently reconstructed exact densities have nonconstant norms $7/2$ for $q_3$ and $887/48$ for $q_5$, which give the sharper three-mode estimates below. The supplied files \texttt{charge\_hop\_3.json} and \texttt{charge\_hop\_5.json} in \texttt{evidence/charges/} list every exact coefficient. Their manifest binds the preserved source bytes and records the entry counts and nonconstant norms.

\section{Uniform coupling windows}\label{sec:windows}
\subsection{A finite-temperature band}
Fix $I=[b,B]\subset(0,\infty)$. Appendix~\ref{app:determinants} supplies an explicit $\Delta_{R,I}>0$ such that $|\det M|\ge\Delta_{R,I}$ for every even $N\ge4R$ and every $\beta\in I$. Matrix entries have modulus at most one, so Cramer's rule gives
\begin{equation}\label{eq:coefficientbudget}
\sum_j|a_j|\le A_{R,I}:=\frac{s!}{\Delta_{R,I}},\qquad
C_{R,I}=2^R(3R-1)A_{R,I}.
\end{equation}
Continue the free witness by
\begin{equation}\label{eq:OU}
O_N(U)=\tfrac12\sum_ja_jQ_{m_j,N}(U).
\end{equation}
Write $F_U(J)=\Tr(\rho_U\D[J]^*O_N(U))$. The coefficients depend on $\beta,N$, but their budget does not depend on $N$. Equation~\eqref{eq:exactcharges} implies $[O_N(U),\rho_U]=0$.

A range-$R$ jump meets at most $3R-1$ translates of a range-$2R$ density. The union of the contributing intervals occupies at most $5R-2$ modes, or the whole ring if smaller. With $\|\D[J]^*(A)\|\le2\|J\|^2\|A\|$, the scalar-free homogeneous components obey
\begin{align}
\|\D[J]^*O_N(0)\|&\le C_{R,I}s(J),\label{eq:freeopbound}\\
\|\D[J]^*(O_N(U)-O_N(0))\|&\le C_{R,I}S_R^*|U|s(J).\nonumber
\end{align}
The first operator is supported on that same union. Applying Theorem~\ref{thm:continuity} to it, and applying the deformation bound directly in the interacting state, gives
\begin{equation}\label{eq:genericdrift}
F_U(J)\ge[\kappa_{R,I}-E_{R,I}|U|]s(J),
\end{equation}
where
\begin{equation}\label{eq:bandwindow}
\begin{split}
\kappa_{R,I}&=2^{R+1}(1+e^{2B})^{-R},\\
\gamma_R&=4(5R-2)\sqrt{10},\\
E_{R,I}&=C_{R,I}(S_R^*+\gamma_RB),\\
u_{R,I}&=\min\{1,\kappa_{R,I}/(2E_{R,I})\}.
\end{split}
\end{equation}
For $R=1$, $N=4,6$, the small-ring estimate after Theorem~\ref{thm:continuity} is bounded by the same conservative state-replacement budget.

For a general jump $J=aI+J_{\mathrm e,0}+J_{\mathrm o}$, the scalar cross term is a coherent commutator. Its charge expectation vanishes because $[O_N(U),\rho_U]=0$. The even--odd cross terms have odd parity and vanish in the even state. Thus
\[
F_U(J)=F_U(J_{\mathrm e,0})+F_U(J_{\mathrm o}).
\]
The bound multiplies $s(J_{\mathrm e,0})+s(J_{\mathrm o})$, never the size of the scalar component. At $|U|\le u_{R,I}$, every nonscalar jump has strictly positive drift. Since the coherent contribution is zero for every $K$, summing contradicts stationarity. This proves the first part of Theorem~\ref{thm:interacting}.

\subsection{A temperature-uniform free local floor}
The exponential loss in $\kappa_{R,I}$ is unnecessary at low temperature. Let $q=\lfloor N/(4R)\rfloor\ge N/(8R)$ and choose $R$ disjoint groups of momentum indices
\[
G_i=\{(2i-R)q,\ldots,(2i-R+1)q-1\},\quad0\le i<R.
\]
All their momenta lie in $[-\pi/2,\pi/2]$, where $f_\beta\ge1/2$. Distinct groups are separated by at least $q+1$ indices, and their total span is less than $N/2$. Hence any intergroup chord is at least $2\sin(\pi/(8R))$.

For a consecutive $R$-mode patch,
\[
C_X=\frac1N\sum_k f_\beta(k)v(k)v(k)^\dagger,
\]
where $v(k)=(1,e^{ik},\ldots,e^{i(R-1)k})$.
In Cauchy--Binet retain one momentum from each group. The $q^R$ retained Fourier determinants are Vandermonde products. Thus
\begin{equation}\label{eq:dR}
\det C_X\ge d_R:=\left(\frac1{16R}\right)^R
\left[2\sin\frac\pi{8R}\right]^{R(R-1)}>0.
\end{equation}
Since all eigenvalues are at most one, each is at least $d_R$. Particle-hole conjugation gives the same estimate for $I-C_X$. Consequently the free local Gaussian density has minimum eigenvalue at least $d_R^R$, and~\eqref{eq:clifford} gives
\begin{equation}\label{eq:kR}
F_0(J)\ge k_Rs(J),\qquad k_R=2^{R+1}d_R^R.
\end{equation}
This is a property of the free local restriction, not of a Gibbs state of a truncated Hamiltonian and not an approximation of the interacting state.

\subsection{Grouped atoms and low temperature}
Let $K_s=s(s-1)/2$ and define
\begin{equation}\label{eq:Vdelta}
V_s=\left(\frac5{18}\right)^{K_s}9^{-s(s-1)(s-2)/6},
\quad\delta_s=\min\left\{\frac12,\frac{V_s}{2^ss!s}\right\}.
\end{equation}
Put $A=\delta_s^{-1/2}$, $A_i=3^iA$, $\ell_i=A_i/8$, and $c=9/8$. Group the Matsubara frequencies $A_a$ of~\eqref{eq:atoms} into intervals $[A_i,cA_i]$. If
\[
\beta\ge\beta_R:=16\pi/A,
\]
each group contains at least $\beta\ell_i/(2\pi)$ atoms. The determinant-product bound in Appendix~\ref{app:determinants} holds for every choice of one atom from each group:
\[
|\det T\det C|\ge H_s:=2^{-s}V_s^2(3/4)^{K_s}.
\]
Writing $t(x)=(\sqrt{1+x^2}+x)^{-1}$, their total weights satisfy
\begin{equation}\label{eq:Omega}
\sum_{a\text{ in group }i}\omega_a\ge
\Omega_i:=\frac{\ell_i\,t(cA_i)^{2p+1}}{4\pi\sqrt{1+c^2A_i^2}}.
\end{equation}
Every determinant contribution has the same sign. Summing over all retained tuples factors the group weights and yields
\begin{equation}\label{eq:coldfloor}
|\det M|\ge D_R:=H_s\prod_{i=0}^{s-1}\Omega_i>0.
\end{equation}
The number of retained atoms grows with $\beta$ and cancels their individual $1/\beta$ weights. At every finite $\beta$ these groups are finite, so no interchange of an infinite sum and a temperature limit is needed.

Set $A_R=s!/D_R$ and $C_R=2^R(3R-1)A_R$. Repeating~\eqref{eq:genericdrift} with~\eqref{eq:kR} gives
\begin{equation}\label{eq:coldwindow}
u_R^{\rm cold}(\beta)=\min\left\{1,
\frac{k_R}{2C_R(S_R^*+\gamma_R\beta)}\right\}.
\end{equation}
For a literal constant-over-temperature statement, define
\begin{equation}\label{eq:literalcold}
c_R=\frac{k_R}{4C_R\gamma_R},\qquad
B_R=\max\{\beta_R,S_R^*/\gamma_R,c_R\}.
\end{equation}
Then $u_R^{\rm cold}(\beta)\ge c_R/\beta$ for $\beta\ge B_R$, completing Theorem~\ref{thm:interacting}. The constants can deteriorate sharply with $R$. This estimate permits $U$ to decrease with temperature; it makes no fixed-$U$ zero-temperature assertion.

\section{Sharper two- and three-mode bounds}\label{sec:smallranges}
\subsection{Two adjacent modes}
For $R=2$ use the unscaled charge $Q_3(U)$. The alias formula~\eqref{eq:alias} shows that $-g_{3,N}$ is minimized at $N=8$ among even $N\ge8$. For $\tau=-1$ its summand is at least $w_at_a^3$; for $\tau=1$, the ratio $t^3(1-z)/(1-t^6z)$ decreases in $z=t^{N-6}\le t^2$. Thus
\[
-g_{3,N}\ge d_8(\beta):=
\frac{\sqrt2\tanh(\beta/\sqrt2)-\tanh\beta}{8}>0.
\]
The positivity follows from strict decrease of $\tanh x/x$. The two-mode covariance has occupations $1/2\pm g_{1,N}$. Cauchy--Schwarz on the ring grid gives
\[
|g_{1,N}|\le\frac{\tanh\beta}{2\sqrt2},\qquad
\lambda_2(\beta)=\frac{1-\tanh\beta/\sqrt2}{2}>0.
\]
Hence the local density is bounded below by $\lambda_2^2I$, and the free drift is at least $\alpha_2s(J)$, with $\alpha_2=16d_8\lambda_2^2$.

A two-mode patch meets at most five translates of the four-mode charge. Its free density norm is at most one and its nonconstant coefficient norm is $7/2<4$, so the deliberately rounded drift norms are $40s(J)$ and $160|U|s(J)$. The free drift occupies at most eight modes. Theorem~\ref{thm:continuity} therefore gives the sufficient window
\begin{equation}\label{eq:u2}
u_2(\beta)=\min\left\{1,
\frac{16d_8(\beta)\lambda_2(\beta)^2}{2(160+1280\sqrt{10}\beta)}\right\}.
\end{equation}
An exact rational interval evaluation gives $u_2(7/10)>1.19305\times10^{-6}$, proving the first rounded certificate. The asymptotics are
\[
\begin{aligned}
u_2(\beta)&\sim\frac{\beta^3}{3840}&& (\beta\downarrow0),\\
u_2(\beta)&\sim\frac{5\sqrt2-7}{10240\sqrt{10}\beta}&& (\beta\to\infty).
\end{aligned}
\]
The latter removes an artificial exponential loss, not a physical low-temperature obstruction.

\subsection{Three consecutive modes}
Now $s=2,p=1,m_0=3,m_1=5$ and $L=N/2-3\ge3$. For $0<y<x<1$ and $\tau=\pm1$, the two column functions in~\eqref{eq:cross} satisfy
\begin{equation}\label{eq:alternant}
|\det[C_j(x_i)]|\ge(x-y)(1-x)(1-y)(1-xy).
\end{equation}
Appendix~\ref{app:sharp} proves this all-order inequality. Combining it with $|\det T|=(x-y)(1-xy)/(2xy)$ and retaining the first two atoms gives the pointwise determinant floor
\begin{equation}\label{eq:Dtwo}
\begin{split}
D_2(\beta)&=\frac{w_0w_1t_0t_1(x-y)^2(1-x)(1-y)(1-xy)^2}
{2(1+t_0^{14})(1+t_1^{14})},\\
x&=t_0^2,\qquad y=t_1^2.
\end{split}
\end{equation}
Here $t_i,w_i$ are~\eqref{eq:atoms}. The negative-alias-sign rings have $N\ge14$, while the positive-sign denominator is at most one; this explains the power $14$ in the bound, including the $N=12$ case.

For odd $m=1,3,5,7$ define the exact fourteen-grid functions
\begin{equation}\label{eq:g14}
g_m(\beta)=\frac{\tanh\beta+2\sum_{j=1}^3
\cos(mj\pi/7)\tanh(\beta\cos(j\pi/7))}{14}.
\end{equation}
The alias summands imply $|g_{m,N}|\le|g_m|$ for $m=1,3,5$ and every even $N\ge12$: positive-sign ratios are at most $t^m$, and negative-sign ratios decrease with $N$. The signs are $(-1)^{(m-1)/2}$. For $m=7$ the same comparison holds for $N\ge14$. At $N=12$ one instead uses $g_{7,12}=g_{5,12}$ and $0<g_{5,12}<-g_{3,12}$, directly from the alias numerators.

The three-mode covariance is tridiagonal, with diagonal $1/2$ and adjacent entry $g_{1,N}$. Its occupations are $1/2$ and $1/2\pm\sqrt2g_{1,N}$. Therefore the free drift margin is bounded below by
\begin{equation}\label{eq:kappa3}
\kappa_3(\beta)=8\left(\tfrac12-\sqrt2g_1(\beta)\right)^2>0.
\end{equation}
The increasing $g_1(\beta)$ has limit $[14\sin(\pi/14)]^{-1}<1/(2\sqrt2)$. The strict inequality follows from the strict sine chord bound on $[0,\pi/4]$.

The interpolation matrix and useful cofactor bounds are
\begin{equation}\label{eq:R3matrix}
M=\begin{pmatrix}g_{3,N}&g_{5,N}\\
(g_{1,N}+g_{5,N})/2&(g_{3,N}+g_{7,N})/2\end{pmatrix},
\end{equation}
\[
b_3=-\tfrac12(g_3+g_7)>0,\quad b_5=\tfrac12(g_1+g_5)>0,
\]
The resulting Cramer bounds are $|a_m|\le b_m/|\det M|$, for $m=3,5$.
The $N=12$ exception just described is needed for the $b_3$ assertion; an $m<N/2$ formula must not be used there without modification.

The exact nonconstant norms of $q_3,q_5$ are $7/2,887/48$. A three-mode jump meets at most six and eight translates, respectively. With the witness half-factor in~\eqref{eq:OU}, the deformation error is
\[
[168|a_3|+(3548/3)|a_5|]|U|s(J).
\]
For each \emph{free harmonic separately}, only six endpoint-touching terms contribute. Its drift norm is at most $48|a_m|s(J)$ and its support is contained in $X\cup(X+m)\cup(X-m)$, at most nine modes. Applying~\eqref{eq:localtrace} to each harmonic separately and then summing gives the state-replacement cost $1728\sqrt{10}\beta(|a_3|+|a_5|)|U|s(J)$. The union for both harmonics may have thirteen modes at $N=14$; no nine-mode assertion is made for that union or for deformed charges.

For any proved floor $D(\beta)\le|\det M|$, a valid window is
\begin{equation}\label{eq:u3}
\begin{split}
E_3(\beta)&=168b_3+\tfrac{3548}{3}b_5
+1728\sqrt{10}\beta(b_3+b_5),\\
u_3(\beta)&=\min\{1,\kappa_3(\beta)D(\beta)/(2E_3(\beta))\}.
\end{split}
\end{equation}
Exact rational intervals at $\beta=7/10$, with $D=D_2$, enclose $D_2$ near $1.44166178416\times10^{-6}$, $\kappa_3$ near $0.620976677920$, and $E_3$ near $404.039034058$. Their exact endpoints certify
\[
u_3(7/10)>1.10786120888\times10^{-9},
\]
so the rounded $10^{-9}$ window is safe. These decimals display the scale; the assertions use rational endpoints.

Appendix~\ref{app:sharp} also proves $|\det M|>10^{-4}$ for $\beta\ge40$, all even $N\ge12$. Thus one may set $D=\max\{D_2,10^{-4}\}$ there. Together with $b_3,b_5\le1/4$, $\kappa_3\ge1/60$ and $\sqrt{10}<19/6$, it proves the second window in~\eqref{eq:rounded}. This completes Corollary~\ref{cor:smallranges}.

\par\medskip\noindent\begin{minipage}{\columnwidth}
\centering\includegraphics[width=\columnwidth]{coupling_windows.pdf}
\captionof{figure}{Floating evaluation of the proved sufficient formulas $u_2$ and $u_3$, with $D=\max(D_2,10^{-4})$ for $\beta\ge40$. The improvement at $40$ is a change of available certificate, not a phase transition. The dashed curve is the simpler $3/(10^{10}\beta)$ certificate on its stated domain. The marked $\beta=0.7$ values use exact rational certification separately; the plot itself is not interval arithmetic.}\label{fig:windows}
\end{minipage}\par\medskip

\section{A separate finite-volume neighborhood theorem}\label{sec:finite}
The size-uniform interacting result excludes one exact target for each coupling. A different free-state argument excludes every state in a finite-volume ball, but requires stronger arithmetic assumptions. We retain the distinction explicitly: none of the interaction windows is a trace-distance floor.

\begin{theorem}[Finite-volume stationary-state exclusion]\label{thm:main}
Fix a positive integer $R$ and $0<\beta<\infty$. Suppose either
\begin{enumerate}
\item $N$ is even, $N\geq4R$, and every harmonic $m_j$ in~\eqref{eq:mj} is coprime to $N$; or
\item $N$ is an odd prime and $N\geq4R-1$.
\end{enumerate}
There is a Hermitian observable $O=\sum_a o_aP_a$, scalar on each complete eigenspace $P_a$ of $\rho_0$, and an $\alpha>0$ such that
\begin{equation}\label{eq:strict}
\Tr\bigl(O\D[J](\rho_0)\bigr)\geq\alpha s(J)
\end{equation}
for every permitted traceless jump. Let $p_a$ be the distinct eigenvalues of $\rho_0$ and set
\begin{equation}\label{eq:constants}
w_* =\max_a|o_a|,\quad b_* =\sum_a|o_a|,\quad
 g=\min_{a\ne b}|p_a-p_b|.
\end{equation}
Then $g>0$ and
\begin{equation}\label{eq:r}
r_* =\min\left\{\frac g6,
\frac{\alpha}{2^{R+2}(w_*+6b_*/g)}\right\}>0
\end{equation}
satisfies
\begin{equation}\label{eq:ball}
\norm{\sigma-\rho_0}_1<r_*\quad\Longrightarrow\quad
\sigma\notin\SNR.
\end{equation}
Thus $\rho_0$ lies outside the trace-norm closure of $\SNR$.
\end{theorem}

All powers of two $N\geq4R$ satisfy the first condition. These families are sufficient; we do not classify every admissible ring size. The radius depends on $N,R,\beta$ and global spectral data. No positive lower bound uniform in $N$ is established. The separation includes arbitrary density matrices in the displayed ball; physical parity-even states are a subclass. Rates may tend to zero and $\norm K$ may diverge along a sequence of generators without evading the theorem.

\subsection{Central witnesses on selected rings}\label{sec:central}
For a positive integer $m$, set
\begin{equation}\label{eq:Qm}
Q_m=\sum_x(c_x^\dagger c_{x+m}+\mathrm{h.c.})
=2\sum_k\cos(mk)n_k.
\end{equation}
With $\zeta=e^{2\pi i/N}$, the energy and charge of an occupation configuration $\boldsymbol n$ are
\begin{equation}\label{eq:galois}
\begin{aligned}
E(\boldsymbol n)&=-\sum_jn_j(\zeta^j+\zeta^{-j}),\\
q_m(\boldsymbol n)&=\sum_jn_j(\zeta^{mj}+\zeta^{-mj}).
\end{aligned}
\end{equation}
If $\gcd(m,N)=1$, the cyclotomic field automorphism $\sigma_m:\zeta\mapsto\zeta^m$ gives $q_m(\boldsymbol n)=-\sigma_m(E(\boldsymbol n))$. Equal energies thus have equal charge values. This equality holds across different particle numbers and parity sectors as well as within them. Since $H_0,Q_m$ are simultaneously diagonal, $Q_m$ is scalar on each complete energy eigenspace. At nonzero finite $\beta$, the complete eigenspaces of $H_0$ and $\rho_0$ agree. Hence $Q_m$ is a real polynomial in either matrix on its finite spectrum.

This is an algebraic use of the degeneracy-preserving cyclotomic mechanism discussed in Ref.~\cite{lee}. It is not a positive map on arbitrary operators or a physical reservoir operation.

\subsection{Odd prime rings}
Let $N$ be an odd prime, $N\geq4R-1$, and $d=(N-1)/2$. The real reflection-even functions on the ring have dimension $d+1$ and cosine basis $1,\cos k,\ldots,\cos(dk)$. Suppose the $2R$ constraint functionals in~\eqref{eq:moments} had a linear dependence. For polynomials of degree at most $R-1$, it would imply
\[
P(u)+f(u)Q(u)=0
\]
at the $d+1\geq2R$ distinct cosine values. Multiplying by $1+e^{-2\beta u}$ yields
\[
(P+Q)(u)+e^{-2\beta u}P(u)=0.
\]
The zero-count argument in Proposition~\ref{prop:exact} implies $P=Q=0$. Thus the constraint map has full row rank. In particular, restricting to the kernel of the first $R$ functionals leaves the final $R$ functionals surjective. A solution to~\eqref{eq:moments} can be chosen using only $\cos(mk)$ with $R\leq m\leq d$. All these $m$ are coprime to prime $N$. Consequently $O=\sum_kW(k)n_k$ is central and obeys~\eqref{eq:alpha}. This route uses no XXZ charge or clustering theorem.

For even rings, Lemma~\ref{lem:even} supplies the moment solution. If every selected $m_j$ is coprime to $N$, then $O=\frac12\sum_ja_jQ_{m_j}$ is central by~\eqref{eq:galois}. Together with~\eqref{eq:alpha}, this proves the strict central-witness input of Theorem~\ref{thm:main}.

\subsection{Transport across complete spectral clusters}\label{sec:transport}
We now prove the abstract finite-dimensional implication used in Theorem~\ref{thm:main}. It isolates why centrality, rather than commutation alone, permits arbitrary coherent control in the whole ball.

Suppose $O=\sum_ao_aP_a$ satisfies~\eqref{eq:strict}, with $P_a$ the complete spectral projectors of $\rho_0$ and constants~\eqref{eq:constants}. Let $\epsilon=\norm{\sigma-\rho_0}_1\leq g/6$. Around each distinct $p_a$, draw a circle of radius $g/3$. Since $\norm{\sigma-\rho_0}\leq\epsilon$, the eigenvalues of $\sigma$ remain in the corresponding separated clusters with the same total multiplicities. Define their Riesz projectors $P_a(\sigma)$ and
\begin{equation}\label{eq:Osigma}
O_\sigma=\sum_ao_aP_a(\sigma).
\end{equation}
Even if a previously degenerate eigenvalue splits, $O_\sigma$ is constant across its whole cluster and commutes exactly with $\sigma$.

On the contours, the old and new resolvent norms are bounded by $3/g$ and $6/g$. The resolvent identity and contour length $2\pi g/3$ imply
\begin{equation}\label{eq:riesz}
\norm{P_a(\sigma)-P_a}\leq\frac{6\epsilon}{g},\qquad
\norm{O_\sigma-O}\leq\frac{6b_*\epsilon}{g}.
\end{equation}
For any trace-class matrix $X$,
\begin{equation}\label{eq:Dbound}
\norm{\D[J](X)}_1\leq2\norm J^2\norm X_1.
\end{equation}
The two-term difference
\begin{align*}
&\Tr(O_\sigma\D[J](\sigma))-\Tr(O\D[J](\rho_0))\\
&\quad=\Tr((O_\sigma-O)\D[J](\sigma))
       +\Tr(O\D[J](\sigma-\rho_0))
\end{align*}
therefore yields
\begin{equation}\label{eq:margintransport}
\Tr(O_\sigma\D[J](\sigma))
\geq\left[\alpha-2^{R+1}\left(w_*+\frac{6b_*}g\right)\epsilon\right]s(J).
\end{equation}
At $\epsilon<r_*$, this is at least $\alpha s(J)/2$. On the other hand,
\[
\Tr(O_\sigma[-iK,\sigma])=0
\]
for every $K$. Scalar parts of a jump add only a coherent commutator to its dissipator, whose expectation also vanishes. Summing~\eqref{eq:margintransport} over the traceless parts gives a positive drift at least $\alpha S/2$ for $S>0$, contradicting stationarity. This completes Theorem~\ref{thm:main}.

Neither a lower bath-rate bound nor a bound on coherent strength appears: $S$ cancels in the sign contradiction. In contrast, simply keeping $O$ fixed near $\rho_0$ would leave a coherent term proportional to $[\sigma,O]$, which arbitrary $K$ can amplify. Also, a merely commuting witness that resolves a degenerate eigenspace cannot be transported by assigning one scalar to that entire cluster. These are different obstructions, not technical normalization choices.

\subsection{Small total Hamiltonian perturbations}\label{sec:perturb}
The same witness gives a separate operator-norm ball around the target Hamiltonian. Label the complete energy projectors of $H_0$ by distinct energies $E_a$ and put
\begin{equation}\label{eq:Delta}
\Delta=\min_{a\ne b}|E_a-E_b|>0.
\end{equation}
\begin{corollary}[Perturbed Gibbs states]\label{cor:V}
Under Theorem~\ref{thm:main}'s hypotheses, define
\begin{equation}\label{eq:eta}
\eta_* =\min\left\{\frac\Delta6,
\frac{\alpha}{2^{R+2}(6b_*/\Delta+2\beta w_*)}\right\}.
\end{equation}
Every Hermitian $V$ with $\norm V<\eta_*$ gives a Gibbs state $\rho_V=e^{-\beta(H_0+V)}/\Tr e^{-\beta(H_0+V)}$ outside $\SNR$.
\end{corollary}
\begin{proof}
Transport complete energy clusters instead of density-matrix clusters. The resulting $O_V$ commutes with $H_0+V$ and hence $\rho_V$, and obeys
\[
\norm{O_V-O}\leq6b_*\norm V/\Delta.
\]
For $H_s=H_0+sV$ and its normalized Gibbs state,
\[
\partial_s\rho_s=-\beta\int_0^1\rho_s^t
(V-\av V_{\rho_s})\rho_s^{1-t}\,dt.
\]
Schatten H\"older gives $\norm{\rho_s^tV\rho_s^{1-t}}_1\leq\norm V$. The expectation term obeys the same bound, so integration in $s$ yields
\begin{equation}\label{eq:gibbs}
\norm{\rho_V-\rho_0}_1\leq2\beta\norm V.
\end{equation}
Using~\eqref{eq:Dbound} with these two estimates retains half the strict margin when~\eqref{eq:eta} holds. Its sum is incompatible with stationarity.
\end{proof}

For a physical fermion Hamiltonian, take $V$ even. It may break translation symmetry, number conservation, or the integrable charge hierarchy, and may include nonintegrable interactions. The norm bound is on the \emph{total} perturbation. For $V=U\sum_xv_x$, the sufficient condition is
\[
|U|\sum_x\norm{v_x}<\eta_*.
\]
This is not a coupling bound uniform in $N$. The transported witness is generally nonlocal, and its constants depend on the global spectrum. The corollary is neither a thermodynamic theorem nor a substitute for bounded-density charge arguments.

\section{Eight sites with an exact certificate}\label{sec:n8}
For $N=8$, $R=2$, take the unscaled witness $O=Q_3$. Write
\begin{equation}\label{eq:g13}
\begin{aligned}
g_1&=\tfrac18\bigl[\tanh\beta+\sqrt2\tanh(\beta/\sqrt2)\bigr],\\
g_3&=\tfrac18\bigl[\tanh\beta-\sqrt2\tanh(\beta/\sqrt2)\bigr].
\end{aligned}
\end{equation}
Since $\tanh(x)/x$ strictly decreases for $x>0$, $g_3<0$. The weighted identity now reads $\Tr(Q_3\D[J](\rho_0))=-2g_3S_{\rho_0}(J)$, where $S_{\rho_0}$ is the derivative-square sum in~\eqref{eq:gram}. The two-mode covariance eigenvalues are $1/2\pm g_1$. Thus its density matrix is bounded below by $(1/2-g_1)^2I$, and~\eqref{eq:clifford} gives the explicit margin
\begin{equation}\label{eq:n8alpha}
\alpha=-16g_3(1/2-g_1)^2>0.
\end{equation}
The different normalization of $Q_3$ is fully reflected in this $\alpha$.

\subsection{Complete spectrum and polynomial identity}
Exact occupation enumeration gives the fifteen distinct values
\begin{equation}\label{eq:n8spec}
\begin{aligned}
E&=2a+\sqrt2\,b,&o_E&=-2a+\sqrt2\,b,\\
a&\in\{-1,0,1\},&b&\in\{-2,-1,0,1,2\}.
\end{aligned}
\end{equation}
The many-body multiplicities sum to $256$ (Fig.~\ref{fig:n8}). No multiplicity gap is inserted into $\Delta$ or $g$. It follows exactly that
\begin{equation}\label{eq:n8const}
w_*=2+2\sqrt2,\quad b_*=12+14\sqrt2,\quad
\Delta=3\sqrt2-4.
\end{equation}
A useful centrality check is $Q_3=p(H_0)$, with
\begin{equation}\label{eq:poly}
\begin{split}
p(x)=\frac{x}{50176}\bigl(&-165x^{12}+8190x^{10}-140140x^8\\
&+1046760x^6-3459456x^4\\
&+4484480x^2-1464320\bigr).
\end{split}
\end{equation}
Substitution in the exact field $\mathbb Q(\sqrt2)$ at every value~\eqref{eq:n8spec} proves the operator identity, because both operators are diagonal in the occupation basis and every full energy block has the indicated charge. The preserved source package also contains an inherited bounded-integer matrix check. That matrix computation is historical, not a new validation of this manuscript.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{n8_spectrum.pdf}
\caption{Exact energy--charge pairs for $N=8$. Markers use one common affine filled-area scale for multiplicity across shapes ($4$ to $48$, with size key); shapes distinguish the three $a$-families in grayscale. Each energy has one charge value even when its eigenspace is degenerate, which is the centrality property needed for transport. Coordinates are plotted from exact $\mathbb Q(\sqrt2)$ data; the rendering is not an additional numerical certificate.}\label{fig:n8}
\end{figure}

\subsection{Rational interval certificate}
At $\beta=7/10$, $\alpha\simeq0.010277844865795192$. The partition function and a lower bound on the density eigenvalue gap are
\begin{equation}\label{eq:gapbound}
\begin{aligned}
Z&=256\cosh^2\beta\cosh^4(\beta/\sqrt2),\\
p_{\min}&=e^{-\beta w_*}/Z,\\
g&\geq p_{\min}(e^{\beta\Delta}-1).
\end{aligned}
\end{equation}
Inserting a lower bound for $g$ in~\eqref{eq:r} is conservative, since both branches increase with $g$. Exact rational interval evaluation retains the rounded certificates in Table~\ref{tab:radii}. The decimal approximations here and in plots do not make the proof decisions.
\begin{table}[tb]
\centering\small
\caption{Certified sufficient open bounds for $N=8$, $R=2$, $\beta=7/10$. The third row is precisely half the second, not a separate claim.}\label{tab:radii}
\begin{tabular}{@{}p{0.62\columnwidth}r@{}}
\toprule
Quantity & Retained bound\\
\midrule
Total perturbation norm $\norm V$ & $8\times10^{-7}$\\
State trace norm $\norm{\sigma-\rho_0}_1$ & $3\times10^{-11}$\\
Trace distance $\tfrac12\norm{\sigma-\rho_0}_1$ & $1.5\times10^{-11}$\\
\bottomrule
\end{tabular}
\end{table}

The preserved computational provenances are kept separate. The inherited certificate uses exact fractions with a 100-term exponential Taylor bound; its recorded isolated rerun reproduced the saved output. A separately written implementation, informed by the source derivation, enumerates occupation energies in $\mathbb Q(\sqrt2)$. It also calculates the charges from the one-particle permutation $k\mapsto3k\pmod8$ for all $256$ occupations, checking one charge per energy against its analytic value and~\eqref{eq:poly} by exact Horner arithmetic. It bounds exponentials by reducing positive arguments to at most $1/16$, using 32 Taylor terms and a geometric tail, followed by outward-rounded interval squaring. It uses a $10^{-50}$ rational grid for interval rounding. It confirms sufficient radii greater than $8.09960008899772\times10^{-7}$ and $3.28491292073885\times10^{-11}$ before rounding down to Table~\ref{tab:radii}. It is not a blind proof review, a matrix-cone sweep, or a Lean check.

These radii are conservative and extremely small. They are not estimated optimal achievable errors and have no demonstrated practical magnitude. Floating-point local-cone eigenvalues at larger sample perturbations, retained only as source diagnostics, do not enlarge either certified universal ball.

\section{Exact relation to local passivity}\label{sec:passivity}
Fix one allowed CAR patch $X$. Let a CPTP map $\mathcal E$ have Kraus operators $A_j\in\A_X$. Then
\begin{equation}\label{eq:CP}
\sum_j\D[A_j](\rho)=\mathcal E(\rho)-\rho,
\end{equation}
because $\sum_jA_j^\dagger A_j=I$. It follows that nonnegativity of $q(J)=\Tr(O\D[J](\rho))$ for every $J\in\A_X$ implies
\[
\Tr\bigl(O(\mathcal E(\rho)-\rho)\bigr)\geq0
\]
for every such patch channel. Conversely, $e^{t\D[J]}$ is a CPTP semigroup with Kraus operators in the finite-dimensional algebra generated by $J,J^\dagger$, hence in $\A_X$. Differentiation at $t=0$ gives $q(J)\geq0$. This is exactly the local-channel passivity condition for the pair $(\rho,O)$, with $O$ playing the observable called $H$ in Ref.~\cite{alhambra}.

When $[O,\rho]=0$, the scalar-shift cross term is a coherent commutator, so $q(cI+J)=q(J)$. The bound~\eqref{eq:strict} is therefore a strict surplus on the nonidentity local operator directions. In a local operator basis it is the positive quadratic form corresponding to the channel-dual criterion, not an unrelated passivity test.

For completeness, a finite CAR patch is a full matrix algebra $M_{2^{|X|}}$ represented with multiplicity. A unitary factorization of that single algebra puts its channels in the usual form $\mathcal E_X\otimes\mathrm{id}$. We use this equivalence patchwise. It does not assert that odd operators on different CAR patches commute, or that one spin factorization makes all overlapping patches local simultaneously. At an even state and with an even observable, parity splitting removes cross terms; sums of patch drifts then give the stated generator inequality.

The robust near-optimality analysis in Ref.~\cite{alhambra} and the spectral block criterion in Ref.~\cite{linowski} are direct predecessors. What must still be supplied here is the strict thermal pair over all prescribed nonlinear local jumps and centrality on full degeneracy blocks. The neighborhood transport is a finite-dimensional continuity consequence once those properties are available. We do not assign novelty to the local-passivity equivalence, arbitrary-$K$ elimination, or the abstract continuity principle.

\section{Relation to earlier results}\label{sec:comparison}
The local-operation separation mechanism is established prior art. Frey, Funo and Hotta prove strong local passivity near a nondegenerate ground state with full local Schmidt rank~\cite{frey}; its finite-system threshold is not a ready-made bound uniform over these gapless rings. Alhambra et al. give an exact Choi characterization and finite-system thresholds~\cite{alhambra}. Section~\ref{sec:passivity} makes the relation to the present jump form explicit. Higher conserved charges, rather than only the physical energy, provide the particular separating observable here.

The thermodynamic statement in Ref.~\cite{alhambra} has a specific clustering/buffer condition and cannot be invoked from qualitative decay alone. There is also a separate limitation of its displayed proof: Appendix E's general-CPTP Lemma 4, Eq.~(E12), is false as stated. For $\mathcal E=\operatorname{Ad}U$ with $U=\operatorname{diag}(399+40i,399-40i)/401$, the superoperator trace defect is $6400/160801$, while the state $|+\rangle\langle+|$ gives $\|I-\mathcal E\|_{1\to1}\ge80/401$. The claimed lower bound after division by $d^2=4$ exceeds the trace defect by $1620/160801>0$. This is a counterexample to that displayed lemma, not a disproof of the thermodynamic theorem's conclusion or a priority certificate for our result. None of our estimates depends on it. A targeted search finding no correction does not establish that none exists.

Finite Fourier Gram matrices and their band-limiting interpretation are standard~\cite{eisler}. The bound~\eqref{eq:dR} is a conservative application of finite Cauchy--Binet and Vandermonde separation, not a new uncertainty principle. Likewise, the grouped-atom argument is a quantitative use of the fixed-sign moment representation rather than a new XXZ charge hierarchy. The Duhamel/reset proof gives a convenient finite-patch modulus in this model; broader locality-of-temperature results have their own hypotheses~\cite{kliesch}.

The weak-interaction Gibbs preparation results of \v{S}m\'id et al.~\cite{smid} and Tong and Zhan~\cite{tong} use filtered, quasi-local ingredients; Tong and Zhan state their uniform gap on even-parity observables. Their tails evade the exact support restriction; no contradiction or quantitative threshold comparison is asserted. The convex-Gaussian representation and classical sampler of Han, Zhao and Liu~\cite{han} likewise do not identify the interacting state as Gaussian or provide a strictly supported physical quantum Lindbladian. The full proofs and optimal temperature dependencies of those constructions are not audited here.

Historical comparison with Evans's CAR dissipators~\cite{evans} and Bahn--Ko--Park's graded Dirichlet forms~\cite{bkp} remains limited to bibliographic and abstract information. The present targeted primary-source audit is therefore not exhaustive priority clearance. No numerical novelty score or broad originality claim is inferred from an unsuccessful search.

\section{Verification, limitations and outlook}\label{sec:verification}
The scientific arguments are analytic except for the explicitly identified rational certificates and scoped proof-assistant results. The complete theorem uses the standard XXZ hierarchy as a cited mathematical input; finite charge reconstructions are checks of its implementation, not a substitute for all-order conservation.

\subsection{Scoped Lean coverage}
The package contains ten positive Lean modules with 59 named theorems. Six inherited modules retain scalar margin propagation, diagonal-selection logic, finite error-budget implications, atom-grid arithmetic and finite-sum alternant recurrence. Four additions verify the finite-matrix conserved-trace and dissipative-duality identities, exact nonlinear coefficient-incidence counting, the all-order two-column alternant factorization and lower bound for both signs, and an explicit nonsingular diagonalizer for the three-mode covariance matrix. The covariance result assumes a real parameter whose square is two and proves the matrix equality; the Fourier bound on its off-diagonal entry remains analytic.

All ten modules compile with Lean 4.35.0 and the recorded Mathlib revision, without theorem placeholders or custom axioms. Printed theorem dependencies contain no \texttt{sorryAx}. Five preserved intentionally false controls are rejected. There are fifteen Lean source files in total, counting those controls; no dependency library was rebuilt. The source inventory, exact build commands, compiler output and SHA-256 bindings are included.

This is not a Lean proof of Theorem~\ref{thm:interacting}. CAR graded-derivative identities, Gibbs Duhamel differentiation, fermionic reset composition, the transfer-matrix hierarchy and its boundary lift, general-range Chebyshev systems, infinite atom sums and transcendental interval enclosures remain analytic or separately computed. The formal nonlinear counting lemma begins with nonnegative coefficient weights; the link from CAR derivatives to those weights is the hand proof in Section~\ref{sec:thermal}. The formal trace identities eliminate a coherent term once commutation is supplied; they do not establish commutation for the physical charge.

\subsection{Independent checks and evidence}
The retained research checkpoints include two separately written mathematical audits of the general-range argument and two of the sharper estimates. Their finite evidence includes exact rational Majorana reconstruction of all 18 $q_3$ and 118 $q_5$ coefficient entries, signed periodic polynomial commutators, all-coordinate local nonlinear drift tests, finite Fourier and grouped-atom checks, and independent rational certificates. Full local Gibbs and fermionic-reset tests check operator-valued residuals rather than only covariance. These supporting research audits are not external peer review.

The manuscript package preserves the cumulative evidence unchanged and distinguishes its recorded executions from the fresh manuscript/Lean build. Figures are generated by deterministic scientific code. Floating curves and finite sampled cones do not determine certified constants. Manuscript review records bind their exact inputs and revisions separately from the earlier scientific reports.

\subsection{Boundaries and plateau}
At $\beta=0$, equal on-site gain and loss preserve the maximally mixed state. At zero hopping in the free model, the thermal state is a product and on-site thermal gain and loss suffice. With the density interaction retained, the zero-hopping Gibbs state is generally correlated. It is nevertheless stationary under each nonscalar on-site dephasing jump $J=n_x$, because every occupation commutes with that diagonal Gibbs state. Thus zero hopping is a genuine boundary of the exclusion claim, without a product-state assertion for the interacting target. At zero temperature faithfulness fails. These cases are outside the stated hypotheses. The interacting theorem does not cover odd rings, separated-mode supports of the same cardinality, projected ensembles, arbitrary chemical potential, or generic nonintegrable perturbations. The separate total-Hamiltonian perturbation ball permits nonintegrable changes at finite volume, but its extensive-norm restriction does not give a size-uniform coupling window.

Coprimality in the neighborhood theorem is substantive. At $N=6$, occupation configurations $\{0,2,4\}$ and $\{1,3,5\}$ both have energy zero and odd parity, but $Q_3$ values $+6$ and $-6$. A merely commuting witness is not necessarily scalar on a degenerate block. Averaging it over that block need not preserve positive local drift. The interacting exact-target theorem never assumes this stronger centrality.

Ancillary modes, repeated resets, time-dependent protocols, quasi-local tails and collective jumps change the resource class. No mixing-time bound, transient-state statement or volume-uniform trace-distance floor follows here. The certified interaction windows are tiny. Finite-size floating searches can improve a particular charge combination well beyond them, and can favor the physical energy at low temperature, consistent with known local passivity. Conversely, a negative direction for one witness at a larger coupling does not construct a stationary generator or prove that every other witness fails.

The useful stopping point of the present proof route is quantitative consolidation: an explicit local modulus, all-range boundary and interpolation control, and defensible small-range constants. Better charge combinations or different stability estimates may improve these numbers, but the preserved finite experiments do not justify a stronger theorem. A useful approximation obstruction as $N$ grows remains open and requires control beyond tiny global spectral gaps.

\appendix
\section{Gaussian reachability reduction}\label{app:reduction}
\begin{proposition}[Auxiliary Gaussian replacement]\label{prop:gaussianreplacement}
Let $\rho$ be a faithful gauge-invariant Gaussian state on finitely many CAR modes, and fix the permitted local patches. There exists a stationary generator for $\rho$ with arbitrary nonlinear jumps on those patches, unrestricted coherent control and at least one nonscalar jump if and only if there exists one with linear creation/annihilation jumps on the same permitted patches, a number-conserving quadratic coherent Hamiltonian and nonzero noise.
\end{proposition}
This auxiliary equivalence is not used in the interacting theorem. We give the proof and covariance conventions because the transpose in the loss matrix matters.

Parity-twirl a stationary generator at an even target to split its jumps into homogeneous parts without enlarging support. In natural modes, write $C_{ij}=\av{d_i^\dagger d_j}=f_i\delta_{ij}$, and define
\begin{equation}\label{eq:AB}
A_{ij}=\sum_a\av{b_{a,i}^\dagger b_{a,j}},\qquad
B_{ij}=\sum_a\av{a_{a,j}^\dagger a_{a,i}}.
\end{equation}
Both matrices are positive: the second is the transpose of a positive Hermitian Gram matrix, which is also positive. Each real-space summand is supported on the original patch. Patchwise Gram factorizations take the form
\[
A=\sum_\nu\overline{u_\nu}u_\nu^{\mathrm T},\qquad
B=\sum_\nu v_\nu\overline{v_\nu}^{\mathrm T},
\]
with each vector supported on its original patch. They give linear creation and annihilation jumps in the same patch. In this covariance convention their drift is
\begin{equation}\label{eq:Vcov}
V=A-\tfrac12\{A+B,C\}.
\end{equation}
A direct check with a linear gain jump $J=\sum_xu_xc_x^\dagger$ gives $\dot C_{ij}=\bar u_i u_j$ at the vacuum; a loss jump $J=\sum_xv_xc_x$ gives the loss matrix $\bar v_jv_i$. These fix the transpose convention in~\eqref{eq:AB}.

For every normalized mode in an eigenspace of $C$ with occupation $f$, its occupation commutes with the target. Stationarity and Lemma~\ref{lem:population}, applied after arbitrary rotation within that block, give
\[
P_f[(1-f)A-fB]P_f=0.
\]
Therefore $P_fVP_f=0$ for every occupation block. Choose a Hermitian one-particle $h$ by
\begin{equation}\label{eq:h}
(h^{\mathrm T})_{ij}=\frac{iV_{ij}}{f_j-f_i}\quad(f_i\ne f_j),
\end{equation}
with arbitrary Hermitian entries inside equal-$f$ blocks. The quadratic Hamiltonian $K_G=\sum_{ij}h_{ij}d_i^\dagger d_j$ has covariance drift $i[h^{\mathrm T},C]=-V$. Linear gain/loss with a number-conserving quadratic Hamiltonian preserves the even gauge-invariant Gaussian family: differentiating Wick determinants with the covariance equation reproduces the CAR moment hierarchy. Here $C$ is fixed, gauge invariance keeps first and anomalous moments zero, and
\[
\av{d_{i_1}^\dagger\cdots d_{i_p}^\dagger d_{j_p}\cdots d_{j_1}}
=\det[C_{i_a j_b}]_{a,b=1}^p.
\]
Unequal-count moments vanish. The monomials span the algebra; uniqueness of the finite master equation gives Gaussian preservation and fixes the replacement state when $C$ is fixed.

If all patch Gram matrices vanish, faithfulness forces every graded derivative to vanish. The only element of the graded center of a finite CAR algebra is an even scalar; hence a nonscalar original jump gives nonzero replacement noise. The converse is immediate because linear jumps are an allowed subclass.

The replacement Hamiltonian may be nonlocal. This is an existence equivalence and preserves neither the prescribed $K$, primitivity, mixing rate, detailed balance, individual jump number conservation, an even-only jump restriction, nor trajectories. The covariance compensation is a standard spectral-stabilizability step; the support-preserving Gram realization is the specific candidate reduction whose historical CAR comparison remains incomplete.

\section{Explicit general-range determinant floors}\label{app:determinants}
We give the finite constants used in Section~\ref{sec:windows}. Keep $s,p,K_s,V_s,\delta_s$ from~\eqref{eq:Vdelta}. For a temperature band $[b,B]$, select the odd integers
\[
Q=2\left\lceil\frac B{\sqrt{\delta_s}}\right\rceil+1,
\quad b_i=3^iQ,\quad a_i=(b_i-1)/2,\quad0\le i<s.
\]
Use precisely these Matsubara atoms. Set $d=y_{a_0}$ and $z_i=y_{a_i}/d$. The elementary inequalities
\[
2A\le\sqrt{1+A^2}+A\le\tfrac52A\qquad(A\ge1)
\]
give $d\le\delta_s$, $\tfrac12 9^{-i}\le z_i\le2\cdot9^{-i}$, and $z_i\le1$. For $i<j$,
\[
z_i-z_j\ge(5/18)9^{-i}.
\]
Consequently $|\det[z_i^j]_{i,j=0}^{s-1}|\ge V_s$.

Divide column $j$ of $[C_j(y_{a_i})]$ by $d^j$. Its entries differ from $z_i^j$ by at most $d^{L-2j}\le\delta_s$, because $L\ge2s-1$ and $z_i\le1$. Expanding by permutations bounds the determinant perturbation by
\[
s![(1+\delta_s)^s-1]\le s!s2^{s-1}\delta_s\le V_s/2.
\]
Thus $|\det C|\ge d^{K_s}V_s/2$.

The Chebyshev determinant has leading factor $2^{(s-1)(s-2)/2}$. Since
\[
\xi(y_j)-\xi(y_i)=\frac{(y_i-y_j)(1-y_iy_j)}{2y_iy_j},
\]
and $y_i\le\delta_s\le1/2$, its absolute value is at least $2^{-(s-1)}d^{-K_s}V_s(3/4)^{K_s}$. The powers of $d$ cancel, giving the product floor
\begin{equation}\label{eq:productfloor}
|\det T\det C|\ge2^{-s}V_s^2(3/4)^{K_s}.
\end{equation}
The formulas include $s=1$, where empty Vandermonde products equal one.

Each selected weight obeys
\[
\omega_{a_i}(\beta,N)\ge\tfrac12 w_{a_i}(B)t_{a_i}(b)^{2p+1},
\]
because the denominator is at most two, $w_a(\beta)$ decreases with $\beta$, and $t_a(\beta)$ increases. Retaining this one noncancelling Cauchy--Binet term gives
\begin{equation}\label{eq:banddet}
\Delta_{R,I}=4^{-s}V_s^2(3/4)^{K_s}
\prod_{i=0}^{s-1}w_{a_i}(B)t_{a_i}(b)^{2p+1}>0.
\end{equation}
This proves the band determinant bound and makes~\eqref{eq:bandwindow} completely constructive.

For the grouped low-temperature estimate, take one atom from each interval $[A_i,(9/8)A_i]$ in Section~\ref{sec:windows}. The same elementary inequalities give the stronger relative bounds
\[
(32/45)^2 9^{-i}\le z_i\le(45/32)^2 9^{-i},
\qquad d\le\delta_s/4.
\]
They imply the weaker bounds used above, so~\eqref{eq:productfloor} holds for every selected tuple. The grid spacing is $\pi/\beta$; an interval of length $\ell_i$ has at least $\beta\ell_i/\pi-1$ atoms. At $\beta\ge16\pi/A$, this is at least $\beta\ell_i/(2\pi)$. Multiplying by the smallest allowed weight gives~\eqref{eq:Omega}. The common-sign expansion from Lemma~\ref{lem:even} then proves~\eqref{eq:coldfloor} without cancellation.

\section{Three-mode alternants and the cold certificate}\label{app:sharp}
\subsection{All-order two-column inequality}
Let $n=L-2\ge1$ and define
\[
h_n(x,y)=\sum_{i=0}^n x^{n-i}y^i,
\qquad B_n=\sum_{j=0}^n(xy)^j-h_n(x,y).
\]
Direct expansion gives
\begin{equation}\label{eq:altfactor}
\begin{split}
&C_1(x)C_0(y)-C_0(x)C_1(y)\\
&\quad=(x-y)(1-xy)
\left[\sum_{j=0}^n(xy)^j-\tau h_n(x,y)\right].
\end{split}
\end{equation}
The finite sums satisfy
\[
B_0=0,\quad B_1=(1-x)(1-y),
\]
\[
B_{n+2}=(1-x^{n+2})(1-y^{n+2})+xyB_n.
\]
Induction gives $B_n\ge(1-x)(1-y)$ for $n\ge1$, $0\le y\le x\le1$. For $\tau=-1$ the bracket in~\eqref{eq:altfactor} is $B_n+2h_n\ge B_n$; for $\tau=1$ it is $B_n$. This proves~\eqref{eq:alternant}. The finite-sum recurrence, exact factorization and both-sign bound are among the scoped Lean results. Their use in an infinite atomic determinant remains analytic.

\subsection{An auxiliary infinite-volume matrix}
The minimum alternant uses $C_0=1-y^3$ and $C_1=y-y^2$. Sum its two-column bound over \emph{all} atom pairs, with each finite-ring weight bounded below by one half of its unaliased weight. Restoring row and column signs gives
\begin{equation}\label{eq:Mstar}
|\det M_N(\beta)|\ge\tfrac14|\det M_*(\beta)|,
\end{equation}
where $M_*=\left(\begin{smallmatrix}A_*&B_*\\C_*&D_*\end{smallmatrix}\right)$ uses only infinite-volume coefficients:
\begin{align*}
A_*&=g_3^\infty+g_9^\infty,& B_*&=g_5^\infty+g_7^\infty,\\
C_*&=(g_1^\infty+g_5^\infty+g_7^\infty+g_{11}^\infty)/2,\\
D_*&=(g_3^\infty+g_5^\infty+g_7^\infty+g_9^\infty)/2.
\end{align*}
Absolute convergence and the fixed sign justify the summation. This is a comparison of determinants at each finite temperature, not an exchange of finite-size and zero-temperature limits.

At infinite inverse temperature, $g_m^\infty=(-1)^{(m-1)/2}/(\pi m)$, so
\[
M_*(\infty)=\frac1\pi
\begin{pmatrix}-2/9&2/35\\186/385&-26/315\end{pmatrix},
\]
\begin{equation}\label{eq:detstarzero}
|\det M_*(\infty)|=\frac{10112}{1091475\pi^2}.
\end{equation}
For odd $m$, $|\cos(mk)|\le m|\cos k|$. The thermal Fourier error is at most
\[
\frac{2m}\pi\int_0^1\frac{x e^{-2\beta x}}{\sqrt{1-x^2}}\,dx
\le m e(\beta),
\]
\[
e(\beta)=\frac1{\pi\sqrt3\beta^2}+\frac{\sqrt3}{\pi}e^{-\beta}.
\]
On $[0,1/2]$, use $(1-x^2)^{-1/2}\le2/\sqrt3$ and extend the elementary integral to infinity. On $[1/2,1]$, use $e^{-2\beta x}\le e^{-\beta}$ and integrate $x/\sqrt{1-x^2}$. Every entry in $M_*$ changes by at most $12e(\beta)$.

For $\beta\ge40$, the elementary inequalities $\pi>3$, $17/10<\sqrt3<2$ and $e^{40}>2^{40}$ imply $e(\beta)<1/8000$. Thus the entry error is below $\delta=3/2000$. The sum of absolute limiting entries is below $3/10$, and the $2\times2$ determinant perturbation is at most $\delta(3/10)+2\delta^2$. With $\pi^2<10$, exact rational arithmetic gives
\[
\frac{10112}{10914750}-\frac3{2000}\frac3{10}
-2\left(\frac3{2000}\right)^2>\frac1{2500}.
\]
Equations~\eqref{eq:Mstar}--\eqref{eq:detstarzero} therefore imply $|\det M_N|>10^{-4}$ uniformly for all even $N\ge12$.

Finally, particle-hole cancellation removes the constant half of $f$, and Cauchy--Schwarz with the exact finite-grid cosine-square averages gives $|M_{1,j}|\le1/4$. Hence the error numerator may be bounded by
\[
E_3\le1013/3+864\sqrt{10}\beta.
\]
The limit $g_1(\infty)=[14\sin(\pi/14)]^{-1}$ yields
\[
\kappa_3(\beta)\ge\kappa_3(\infty)>1/60.
\]
The last strict inequality is certified by rational sine and square-root enclosures. For $\beta\ge40$, $\sqrt{10}<19/6$ and a final rational comparison prove
\[
2E_3\frac3{10^{10}\beta}<\frac1{60}\frac1{10^4}.
\]
This is precisely the half-margin condition for the simpler cold window in~\eqref{eq:rounded}.

\subsection{Interval arithmetic and proof boundary}
The supplied small-range certificate programs use fractions with explicit outward rounding, Machin's formula for $\pi$ with alternating remainders, integer square-root bounds, bounded-derivative sine/cosine Taylor remainders, and positive exponential-series tails. No floating value decides a certificate inequality. Their exact $\beta=7/10$ calculations, coefficient-norm checks and cold rational comparisons are separate from the analytic support, hierarchy and continuity proofs. A finite Fourier grid or a positive local-cone sample is only a diagnostic and cannot replace any of those arguments.

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}